\documentclass[11pt,a4paper]{article}
\usepackage[margin=23.5mm,top=24.5mm,bottom=23.5mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,enumitem,xcolor,tikz,fancyhdr,titlesec}
\usepackage[colorlinks=true,allcolors=teal]{hyperref}
\definecolor{ink}{HTML}{163654}
\definecolor{sea}{HTML}{006D69}
\definecolor{cool}{HTML}{ECF6F5}
\definecolor{warm}{HTML}{AB421D}
\hypersetup{pdftitle={Five subsequential limits in highly connected counterexamples to Tuza's saturation conjecture},pdfauthor={Xidan Song}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{0.65em}{}
\titlespacing*{\section}{0pt}{2ex}{1ex}
\newcommand{\sat}{\operatorname{sat}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\co}{\operatorname{co}}
\newcommand{\Sx}{S^*}

\newcommand{\topic}[1]{\par\smallskip\noindent{\bfseries\color{sea}#1}\enspace}
\setlist[itemize]{label=$\bullet$,leftmargin=17pt,itemsep=3pt,topsep=4pt}
\begin{document}
\begin{center}
{\Large\bfseries\color{ink} Five subsequential limits in highly connected\\[3pt]
 counterexamples to Tuza's saturation conjecture\par}
\vspace{7pt}
{\large Xidan Song\par}
{\small School of Computer Science, Wuhan University\par}
{\small\href{mailto:liuqingdamafen@whu.edu.cn}{\texttt{liuqingdamafen@whu.edu.cn}}
 \qquad ORCID \href{https://orcid.org/0000-0003-2612-6296}{0000-0003-2612-6296}\par}
\vspace{2pt}{\small 28 December 2026\par}
\end{center}
\begin{abstract}
Lu, Pan and Zhang constructed a $111$-vertex graph for which the
normalized saturation number does not converge. We determine all five
subsequential limits for that graph. For each integer $K\ge3$, we
construct a graph $F_K$ of order $K+108$ with vertex connectivity
exactly $K$ and no universal vertex. The limits for $F_K$ are
$K+41/2+i/28$ for $i=0,1,2,3,4$. The saturation number is eventually
affine on each residue class modulo $28$, and no smaller modulus
suffices even for convergence of the normalized sequence on all its
residue classes.
\end{abstract}

\section{Introduction}
A finite simple graph $G$ is $F$-saturated if it contains no copy
of $F$ and inserting any missing edge creates one. Copies need not
be induced. Write $\sat(n,F)$ for the minimum number of edges in
such a graph of order $n$. Tuza \cite{Tuza} conjectured that
$\sat(n,F)/n$ always converges for fixed $F$ with an edge.
Lu, Pan and Zhang \cite{LPZ} disproved this with a $3$-connected
graph $H$. We start from their graph and keep the size of the
repeated cliques fixed as connectivity increases.

\topic{Theorem 1.}
For each integer $K\ge3$, the graph $F_K$ of Section 2 has
$K+108$ vertices, vertex connectivity exactly $K$, and no universal
vertex. We have $F_3=H$. Let $t=K-3$, $q=10+t$ and
$\lambda=q+27/2$. For $0\le j<28$ put
\[
 d_j=\begin{cases}
 j&0\le j\le2,\\
 3&j\in\{3,7,14,21,22\},\\
 4&\text{otherwise}.
 \end{cases}
\]
For each $K,j$ there is a constant $c_{K,j}$ such that for all
sufficiently large integers $m$,
\begin{equation}\label{main}
 \boxed{\displaystyle \sat(q+28m+j,F_K)=(28q+378+d_j)m+c_{K,j}.}
\end{equation}
For $0\le j\le3$, one can take $c_{K,j}=\binom{q+j}{2}+3j$.
The threshold for $m$ may depend on $K$.

\smallskip\noindent\textbf{MSC 2020.} 05C35, 05C75.\quad
\textbf{Keywords.} Graph saturation, vertex connectivity, subsequential limits.

\newpage
\topic{Consequences.}
The set of subsequential limits of $\sat(n,F_K)/n$ is exactly
\[
 \left\{K+\frac{41}{2}+\frac{i}{28}\ \middle|\ i=0,1,2,3,4\right\}.
\]
The difference between the largest and smallest limits is $1/7$,
independently of $K$. The least positive modulus giving convergence
on every residue class is $28$. For the original graph the values are
\[
 \frac{658}{28},\quad\frac{659}{28},\quad
 \frac{660}{28},\quad\frac{661}{28},\quad\frac{662}{28}.
\]
The offset $j$ is measured from $q$. For instance, when $K=3$ the
second value occurs at $n\equiv11\pmod{28}$.

\topic{Related work.}
The starting graph, the two minimum-weight cases and the basic
overlap tests come from Lu, Pan and Zhang \cite{LPZ}, who use the
weight method of Cameron and Puleo \cite{CP}. Jung \cite{Jung}
reports the limit $659/28$ for $H$ on the progression above and
describes a different family with arbitrary connectivity. The
public abstract states conditional lower bounds for that family
when the connectivity is at least four. Our comparison is limited
to that public record. Here the period stays fixed at $28$, and
we determine the eventual increment in each class for every $K$.
In a different direction, P\'alv\"olgyi \cite{Pal} reports a graph
whose normalized saturation number fails to converge on every infinite
arithmetic progression.

\topic{Proof strategy.}
Fix $K$. A sufficiently large $F_K$-saturated graph satisfying
\eqref{cheap} contains many disjoint cliques of order $28$ complete
to a common core of size $q$. Call these cliques blocks. The
\emph{boundary} of a block counts its edges to points outside both
the core and the block. If even one block has boundary at most three,
then the offset belongs to $\{0,1,2,3,7,14,21,22\}$. The last four
possibilities arise from intersections of other $28$-cliques.

The proof has three steps.
\begin{enumerate}[leftmargin=20pt,itemsep=4pt,topsep=3pt]
\item Sections 3--7 show that each block has boundary at least $d_j$.
A degree count charges small boundaries at both endpoints. This gives
a lower bound of $(\lambda+d_j/28)n-O_K(1)$.
\item Sections 8--10 give the matching upper bound up to $O_K(1)$.
In the constructions all but a bounded number of the repeated cliques
have boundary exactly $d_j$. For $j\le3$ the extra contacts contribute
to the constant term.
\item Section 11 shows that an extremizer contains many identical
blocks. Replicating a block and deleting one from an extremizer
of the next order on the progression give the two inequalities for
an exact recurrence.
\end{enumerate}
The proof is combinatorial. An external numerical check is not
needed for any of the implications. In discussing an embedding, a
\emph{role} means a vertex of $F_K$. We often identify a set of
roles with its image in the host graph. A vertex \emph{sees} a set
if it is adjacent to every point of the set.

\topic{Author's note.}
The author asked whether the Lu--Pan--Zhang construction could be
extended to arbitrary vertex connectivity. OpenAI ChatGPT was used
extensively to develop and check the mathematical arguments and to
draft and revise the text and figures. The supplementary scripts
in the \href{https://doi.org/10.5281/zenodo.25705320}{Zenodo archive}
test specific embeddings and finite cases. They do not formally
verify Theorem 1.

\newpage\section{The graph and a basic construction}
Put $r=28$. Start with disjoint cliques $A,B,C,D,S$ of orders $28,28,23,22,10$. Choose $a\in X\subset A$ and $b\in Y\subset B$ with $|X|=|Y|=3$. Write $S=U\sqcup V\sqcup\{z\}$ with $|U|=5$ and $|V|=4$. Add $ab$, join $S$ completely to $X\cup Y$, $U$ to $C$, and $V$ to $D$. This is the base graph $H$ of \cite{LPZ}.

Adjoin $t$ new vertices $Z$ as a clique joined to $H$. Delete a matching covering $2\lfloor t/2\rfloor$ vertices of $Z$. Fix $c_0\in C$. For odd $t$, delete also the edge from the unmatched vertex to $c_0$. This defines $F=F_K$. Set $\Sx=S\cup Z$. We will use the four disjoint large cliques
\[
 A,\qquad B,\qquad C^*=C\cup U,\qquad D^*=D\cup V
\]
of sizes $28,28,28,26$. Their union contains all old vertices except $z$.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},line cap=round]
\foreach \x/\y/\lab/\sz in {0/0/A/r,9/0/B/r,0/-2/C/23,9/-2/D/22}{
 \draw[ink,fill=ink!4,rounded corners=4pt] (\x-1.32,\y-.57) rectangle (\x+1.32,\y+.57);}
\node at (-.48,0) {$A$};
\node at (9.48,0) {$B$};
\node at (0,-2) {$C\ (23)$};
\node at (9,-2) {$D\ (22)$};
\draw[sea,fill=cool,rounded corners=4pt] (2.72,-2.6) rectangle (6.28,-.73);
\node[sea] at (4.5,-1.06) {$S\ (10)$};
\tikzset{box/.style={rectangle,draw=sea,rounded corners=2pt,fill=white,inner sep=5pt}}
\node[box] (x) at (.67,0) {$X$};
\node[box] (y) at (8.33,0) {$Y$};
\node[box] (u) at (3.37,-2) {$U$};
\node[box] (v) at (5.63,-2) {$V$};
\node at (4.5,-2) {$z$};
\draw[sea,line width=1.7pt] (x.south) -- (2.72,-1.15) (y.south) --(6.28,-1.15) (u.west)--(1.32,-2) (v.east)--(7.68,-2);
\draw[warm,thin] (x.east)--node[above,text=warm] {single edge $ab$} (y.west);
\end{tikzpicture}

{\small\color{ink}The base graph $H$. The five large boxes are cliques. Thick lines denote complete joins.}
\end{center}

\topic{Connectivity.}
The order is $111+t$. Old vertices keep old nonneighbors and each new vertex misses one other vertex. Removing $Z\cup X$ separates $A\setminus X$. After fewer than $t+3$ deletions, if $Z$ is gone then at most two old vertices were deleted and $X,Y,U,V$ all survive in part, linking every remaining clique to the surviving part of $S$. Otherwise a surviving $v\in Z$ sees all other remaining vertices with at most one exception $x$. If this exception survives, then every vertex of $Z\setminus\{v,x\}$ and every vertex of $C$ other than $c_0$ is a common neighbor of $v,x$ in $F$. Even five such points of $C$ together with those new vertices give at least $t+3$ common neighbors. At least one survives. Hence $\kappa(F)=t+3$.

\topic{Deletion.}
Removing ten vertices from $H$ leaves a component larger than $28$. If $S$ is deleted use $ab$. If part of $S$ remains, the surviving parts of $A,B,S$ give at least $56$ connected vertices when $X,Y$ both survive in part, or at least $31$ on the surviving side if just one survives. If $X\cup Y$ was removed, at most four other vertices were removed and a surviving member of $U$ joins at least $29$ survivors of $C\cup S$. The same property holds after $q$ deletions from $F$, by the same argument if all of $Z$ is deleted. Otherwise a surviving new vertex sees at least $99$ other survivors.

To see that $J_m=K_q\vee mK_{28}$ (a clique joined to $m$ disjoint $28$-cliques) avoids $F$, enlarge the preimage of its $q$-vertex core to $q$ deletions. A remaining component of size greater than $28$ could not fit outside the core. For $m\ge4$, inserting any cross-block edge realizes $ab$ with $A,B$ in the two blocks, $\Sx$ in the core, and $C,D$ in two spare blocks. Every missing edge is of this kind, so $J_m$ is saturated.

\newpage
\section{A reduction for sparse saturated graphs}
Fix $K$ for the rest of the proof and write $F=F_K$.
Consider a sequence of $F$-saturated graphs $G$ with $n\to\infty$ and
\begin{equation}\label{cheap}
 e(G)\le(\lambda+4/28)n+O_K(1).
\end{equation}
We establish the structure forced by this inequality before constructing examples for every residue. Put $L=2\lambda=2q+27$, $d_\ast=q+27$. For $ij\in E(F)$ its codegree $\co(ij)$ is the number of common neighbors, and its weight, following \cite{CP,LPZ}, is
\[
 \wt(ij)=\max\{d_F(i),d_F(j)\}+\co(ij).
\]
Every edge has weight at least $L+1$. The unique edge of minimum codegree $q$ is $ab$, with endpoint degrees $d_\ast+1$ and weight $L+1$. The edges of codegree $q+1$ are exactly $ix$ with $i\in S$, $x\in(X\setminus\{a\})\cup(Y\setminus\{b\})$. Among these, exactly those with $i\in V\cup\{z\}$ tie $ab$ in weight. There are no further ties.

\topic{Verification.}
Within the four large cliques the codegree is at least $24+t$ and the weight at least $49+2t$. The one possible loss at $c_0$ still leaves at least $25+t$ common neighbors on its clique edges, each with another endpoint of degree at least $27+t$. An edge of $S$ has codegree at least $q+4$ with an endpoint of degree at least $d_\ast$. Between $S$ and $X\cup Y$ the codegree is $q+1$, increased by one for $a,b$. The maximum endpoint degree is $d_\ast+1$ if an endpoint belongs to $U\cup\{a,b\}$ and $d_\ast$ otherwise. Each new vertex has degree $109+t$, and on an incident edge the codegree is at least $(15+t-1)-1$ for an old endpoint, or $(109+t)-2$ for a new one. Indeed the new vertex misses only one other vertex, and every old degree is at least $15+t$.
\topic{Accounting.}
Let $G$ be $F$-saturated. For each nonedge $vw$ a copy of $F$ in $G+vw$ necessarily uses $vw$. The corresponding edge has codegree at most $|N_G(v)\cap N_G(w)|$ and maximum endpoint degree at most $1+\max\{d_G(v),d_G(w)\}$. In particular, every nonedge has at least $q$ common neighbors.

Choose a minimum-degree vertex $u$. If $\delta(G)\ge L+1$, the degree sum contradicts \eqref{cheap} for large $n$. Otherwise put $W=N_G[u]$, $R=V(G)\setminus W$, so $|W|\le L+1$. For each $v\in R$ put
\[
 b_v=|N_G(v)\cap W|,\qquad \epsilon_v=d_G(v)+b_v-L,\qquad
 E=\sum_{v\in R}\epsilon_v .
\]
For $uv$ the common neighbors number $b_v$. The maximum endpoint
degree of its role is at most $d_G(v)+1$ by minimality of $d_G(u)$.
Thus $b_v\ge q$ and $L+1\le d_G(v)+1+b_v=L+1+\epsilon_v$. Counting edges yields
\begin{equation}\label{count}
 2e(G)=2e(G[W])+L|R|+E,\qquad d_R(v)=L+\epsilon_v-2b_v.
\end{equation}
Call $v$ tight if $\epsilon_v=0$. Both bounds on the edge mapped to $uv$ are then equalities and its weight is $L+1$. If no tight vertices exist, $E\ge |R|$ contradicts \eqref{cheap}. There are two alternatives.
\begin{itemize}
\item \textbf{Type I.} The edge is $ab$, $b_v=q$, and $d_G(v)=d_G(u)=d_\ast$.
\item \textbf{Type II.} Writing $p$ for $i$, the edge is $px$ with $p\in V\cup\{z\}$, $b_v=q+1$ and $d_G(v)=d_\ast-1$.
\end{itemize}
In Type I both endpoints of $ab$ require degree $d_\ast+1$ after insertion, forcing $\delta(G)=d_\ast$. This precludes a tight vertex of Type II. Hence the type is common to all tight vertices.

\newpage
\section{Excluding Type II at low density}
In Type II we prove
\begin{equation}\label{type2}
 |R|\le 2E+2M,\qquad M=1+25^2.
\end{equation}
Together with \eqref{count} this contradicts \eqref{cheap}, since
$1/2>8/28$. Here $d_G(u)\le d_\ast-1$, so no insertion $uv$ with
$v\in R$ can represent $ab$, which needs degree $d_\ast+1$ at both ends. Hence $b_v\ge q+1$ for all $v\in R$,
and $d_R(v)\le25+\epsilon_v$, with $d_R(v)=25$ for tight vertices.

Say two vertices are far if their distance in $G[R]$ exceeds two,
allowing infinite distance. For far tight vertices $v,w$ all common
neighbors lie in $W$ and number at most $q+1$. After adding $vw$
both degrees equal $d_\ast$. Its role has weight at most
$d_\ast+q+1=L+1$ and cannot be $ab$. Thus it is an edge $px$ of
Type II, and its $q+1$ common neighbors exhaust the $W$-neighbors
of both $v,w$.

\topic{Two different neighborhoods.}
Suppose two tight vertices have different neighborhoods in $W$.
Every tight vertex is within distance two in $G[R]$ of at least one
of them. The two centers and their direct neighbors account for
at most $2+50$ vertices. Each distinct middle vertex $w$ in the
union of the two neighborhoods in $R$ contributes at most
$d_R(w)-1\le24+\epsilon_w$ more, since it already sees a center.
Thus there are at most $2M+E$ tight vertices and at most $E$
others, giving \eqref{type2}.

\topic{A common neighborhood.}
Otherwise all tight vertices have the same $W$-neighborhood $P_2$.
Call a tight vertex eligible if it can represent $p$ in some
insertion at a far tight pair. For each eligible vertex $v$ fix
one witness, writing $x\in X\setminus\{a\}$ by symmetry. The images
of $(\Sx\setminus\{p\})\cup(X\setminus\{x\})$ are exactly $P_2$.
The image $w'$ of $b$ is an old neighbor of $v$ in $R$, since
it is distinct from those images. It sees at least $q$ of them,
the images of $\Sx\setminus\{p\}$ and $a$. Assign $v$ to $w'$.

At least $27-(b_{w'}-q)$ images of $B\setminus\{b\}$ are in $R$.
No image of $B$ in $R$ is tight. Indeed, if a member of $B$ maps to $W$,
that image is outside $P_2$ and has no tight neighbor in $R$. Otherwise
all of $B$ is in $R$, exceeding the internal degree of a tight
vertex. No edge of $B$ uses the insertion. Consequently the number
of tight neighbors of each receiving vertex $w'$ is at most
\[
 d_R(w')-27+(b_{w'}-q)=d_G(w')-d_\ast\le\epsilon_{w'}.
\]
If all tight vertices are eligible there are at most $E$ of them. Otherwise fix an
ineligible tight vertex $v_0$. Every other ineligible tight vertex
is within distance two of it, since an insertion at a far pair makes
at least one endpoint eligible. Count $v_0$ and its direct tight
neighbors first, at most $26$ points. Cover the eligible vertices
by their receivers and the remaining ineligible ones by the
$25$ middle vertices in $N_R(v_0)$. A receiver which is also a
middle vertex covers at most $\epsilon_{w'}$ points in total,
since both kinds are tight neighbors. Each other middle vertex $w$
covers at most $24+\epsilon_w$ points after excluding $v_0$.
This gives at most $26+25\cdot24+E=M+E$ tight vertices, proving
\eqref{type2} in the remaining case.

\newpage
\section{Type I forces a common core}
For a tight vertex $v$, insertion of $uv$ represents $ab$. The image of $\Sx$ exhausts $P_v=N_G(v)\cap W$, a set of size $q$ spanning a copy of $F[\Sx]$. The other $r-1$ vertices in the copy of $A$ or $B$ containing $v$ exhaust $N_R(v)$, where neighborhoods in $R$ are taken in $G[R]$. Thus $Q_v=N_R[v]$ is an $r$-clique. These two facts alone do not require that every edge between $P_v$ and $Q_v$ be present.

\topic{Packing.}
Under \eqref{cheap}, $E\le (8/28)n+O_K(1)$ by \eqref{count}. Choose a maximal family of pairwise disjoint $Q_v$ and write $D_0$ for their union. Every tight vertex outside $D_0$ has a neighbor in $D_0$ by maximality. Each $x\in D_0$ has at most $d_R(x)-(r-1)\le\epsilon_x$ neighbors outside its chosen clique in $R$. Counting those tight vertices and all non-tight vertices gives
\[
 |D_0|\ge |R|-2E \ge (1-16/28)n-O(1).
\]
In particular the number $\ell$ of chosen cliques is linear in $n$. We work with sufficiently large $n$ throughout, with all bounded quantities allowed to depend on $K$ and the fixed constant in \eqref{cheap}.

The tight centers of two different chosen cliques are nonadjacent and have no common neighbors in $R$. They must have at least $q$ common neighbors. Consequently their sets $P_v$ are the same set $P$, and $G[P]$ contains a spanning copy of $F[\Sx]$.

\topic{Regular vertices.}
Call $y\notin P$ regular if it is complete to $P$ and belongs to an $r$-clique in $G-P$ containing at least three vertices complete to $P$, counting $y$ itself, with the following compatibility condition. There must be an embedding of $F[\Sx]$ onto $P$ whose $Z$-images see the entire witnessing clique. Call the other vertices outside $P$ exceptional.

If the closed neighborhood of $y\notin P$ misses a chosen clique $Q_v$, then $yv$ is missing and $N_G(v)=P\cup(Q_v\setminus\{v\})$. Their common neighborhood lies in $P$ and hence equals $P$. Hence adding $yv$ represents $ab$ with $\Sx$ mapped onto $P$. By symmetry take $b$ to $y$. Then $B$ gives the required clique in $G-P$ and $Y$ supplies its three vertices complete to $P$. The image of $Z$ witnesses compatibility. Thus $y$ is regular. Each exceptional vertex has degree at least $\ell-1$, so there are $O(1)$ exceptions by $2e(G)=O(n)$. All but $O(1)$ of the chosen cliques consist entirely of regular vertices.

\topic{Blocks.}
Call any $r$-clique of $G-P$ consisting of regular vertices a block. There are linearly many disjoint blocks. In any argument involving two $r$-cliques, we may choose three spare blocks avoiding both cliques and any fixed bounded number of additional points. Each point rules out at most one of the disjoint blocks.

A block cannot have an edge to a regular vertex with a witnessing clique disjoint from the block. Otherwise map $A,B$ to the cliques, $ab$ to the edge, $X,Y$ to vertices complete to $P$, $C,D$ to spare blocks and $\Sx$ to $P$ by the compatible embedding. All required edges to $Z$ exist by compatibility and the completeness of each block to $P$. This realizes $F$.

\newpage

\section{Intersection rules and the boundary count}
Call a vertex outside $P$ deficient if it misses a vertex of $P$. We first prove the following rules for two distinct $28$-cliques $M,N$ of $G-P$. For this paragraph suppose that all vertices of $M\cup N$ see $P$ except possibly for a set of at most three marked vertices, each seeing at least $P\setminus\{p\}$ for the same $p\in P$. This includes the case of two blocks. Within these rules, full means unmarked and complete to $P$.

\topic{Core placements.}
In each of the three embeddings below, $Z$ and ten other vertices go into $P$. We may prescribe the old role for $p$. Indeed, $G[P]$ contains a spanning copy of $F[\Sx]$, so missing edges in $G[P]$ form a matching of size at most $\lfloor t/2\rfloor$. If $p$ has a missing partner $p'$, give $p'$ a role nonadjacent to that of $p$, as specified below. All remaining missing pairs can occupy deleted pairs of $Z$. When $p$ has no partner we use all missing pairs within $Z$. In either case we assign the remaining prescribed roles bijectively to the free positions, which are complete to the rest of the core. For odd $t$, the missing edge of $F$ incident with $c_0$ imposes no additional adjacency requirement. If there is no deficiency, $p$ may be any core point. We take spare blocks disjoint from the specified cliques and any extra point $w$, also avoiding the third clique in Section 7.

\begin{itemize}
\item \textbf{Five full neighbors.} No full vertex $w$ outside $P\cup M$ sees five full points in $M$. Otherwise put $Z,X,Y,V$ in $P$, assigning $p$ to $X\setminus\{a\}$ and its partner to $Y\setminus\{b\}$. Map $U$ to the five points, $C$ to the rest of $M$, and $z$ to $w$. Use spare blocks for $A\setminus X,B\setminus Y,D$. All marked points used in $M$ are in $C$, which needs no edge to the role at $p$.
\item \textbf{Small overlap with a full point.} If $1\le |M\cap N|\le5$ and $w$ in the intersection is full, send $u_0\in U$ to $w$. Put $Z,X,Y,U\setminus\{u_0\}$ in $P$ as above. Fill $M$ with $u_0,D,V,z$, assigning marked points to $D$. Put $C$ into $N\setminus M$, of size at least $23$. Use spare blocks for $A\setminus X,B\setminus Y$. The marked points in $C$ or $D$ need no edge to the role at $p$.
\item \textbf{Only marked points in the overlap.} If $M\cap N$ is nonempty and contains only marked points, send $x\in X\setminus\{a\}$ to one of them. Put $Z,X\setminus\{x\},Y,U$ in $P$, giving $p$ a role in $Y\setminus\{b\}$ and its partner the other nondesignated point of $X$. Place $A\setminus X$ on $25$ full points of $N$ and $D,V,z$ in $M\setminus\{x\}$, assigning other marked points there to $D$. The full points selected in $N$ avoid $M$ by hypothesis. Neither $x$ nor $D$ needs an edge to the role at $p$. Put $B\setminus Y,C$ in spare blocks.
\end{itemize}
Each placement would give $F$, a contradiction. For two blocks the second rule excludes overlaps of sizes one to five. For larger overlaps any vertex in the difference contradicts the first rule. In particular, blocks are pairwise disjoint and by Section 5 there are no edges between them.

\newpage
\topic{Counting.}
Let $\mathcal B$ be the family of blocks, $O$ the set of regular vertices, and $D_1$ the regular vertices outside the blocks. For $Q\in\mathcal B$ let $a(Q)$ count the edges from $Q$ to vertices outside $P\cup Q$. If $a(Q)<27$, all these edges go to exceptions. Indeed a different $28$-clique meeting $Q$ in $i$ points already contributes $i(28-i)\ge27$ boundary edges. A regular neighbor would therefore have a disjoint witnessing clique, which Section 5 excludes.

The vertices of $P$ contribute at least $q|O|$ to the degree sum. The regular vertices contribute at least $d_\ast|O|+\sum_Q a(Q)$. Each member of $D_1$ has an exceptional neighbor in its witnessing clique, since otherwise that clique would itself be a block. These incidences and the boundaries of size below $27$ use disjoint sets of edges since their regular endpoints lie in $D_1$ and in blocks, respectively. Counting both at their exceptional ends gives
\begin{equation}\label{bound}
 2e(G)\ge L|O|+|D_1|+
 \sum_{Q\in\mathcal B}a(Q)\big(1+\mathbf1_{\{a(Q)<27\}}\big).
\end{equation}
Here $|O|=28|\mathcal B|+|D_1|=n-O_K(1)$. If every boundary has size at least $d$, $0\le d\le4$, each summand is at least $2d$, and $|D_1|\ge(2d/28)|D_1|$. Thus
\[
 e(G)\ge(\lambda+d/28)n-O_K(1).
\]

\section{A block with at most three boundary edges}
Fix a block $Q$ with $h=a(Q)\le3$. Choose $v\in Q$ incident with no
boundary edge, so $N_G[v]=\Omega:=P\cup Q$. For each exception $y$ put
\[
 b(y)=|N_G(y)\cap Q|,\qquad f(y)=|P\setminus N_G(y)|.
\]
By Section 6, $\sum_y b(y)=h$. The nonedge $vy$ has exactly
$q+b(y)-f(y)$ common neighbors. Hence $b(y)\ge f(y)$.

\topic{When can $vy$ play $ab$?}
Suppose a copy in $G+vy$ maps $a$ to $v$ and $b$ to $y$, interchanging
$A,B$ if necessary. The $27+q$ old neighbors required at $v$ exhaust
its neighborhood in $G$. Thus $A\cup\Sx$ fills $\Omega$, and $B$ lies
entirely outside $\Omega$. If $\Sx$ maps onto $P$, then $B$ witnesses
regularity of $y$. The three vertices of $Y$ see $P$ and all of $B$
sees the images of $Z$. This is impossible.

Every exception touches $Q$. Indeed, if $b(y)=0$ then $f(y)=0$,
and the common neighborhood is exactly $P$. Only $ab$ has codegree
at most $q$, so its $q$ common neighbors would force the excluded
placement of $\Sx$.

If some witness maps $ab$ to $vy$, at least one vertex of $\Sx$ maps into
$Q$. Each such image sends three distinct edges to $Y$ outside
$\Omega$. All these edges were in $G$ since none uses $v$. Hence
$h=3$, precisely one point of $\Sx$ lies in $Q$, and the three
boundary edges have the same endpoint there. Their other endpoints,
the images of $Y$, are exceptional by Section 6. These are all the
exceptions. They form a set $T$ in a $28$-clique $M_0$ (the image of
$B$), and see all of $P$ except possibly the unique point $p$ not
used by $\Sx$. We mark all three even if some see $p$.

\newpage
\topic{Case I. No witness for any $vy$ uses $ab$ as the new edge.}
For every exception $y$ the codegree bound gives $b(y)\ge1+f(y)$.
Thus $\sum_y(1+f(y))\le h\le3$, so at most one point is deficient.
Suppose $f(y)\ge2$. Equality is forced, with $f(y)=2$, $h=b(y)=3$,
and no other exception. No point of $Q$ sees a vertex outside $\Omega$
other than $y$ in $G+vy$.

The inserted edge has exactly $q+1$ common neighbors, so it must
represent $ix$ with $i\in S$ and, up to symmetry, $x\in X\setminus
\{a\}$. The common neighbors of this pair in $F$ are precisely
\[
 \mathcal C=(\Sx\setminus\{i\})\cup(X\setminus\{x\}).
\]
Their images exhaust the $q-2$ neighbors of $y$ in $P$ and the three
old neighbors of $y$ in $Q$. In particular only two positions of $P$
remain free, and all neighbors of $y$ in $\Omega$ after insertion
are accounted for by $\mathcal C$ and $v$. The set $Y$ is disjoint
from $\mathcal C$.
\begin{itemize}
\item If $v$ represents $i$, then all of $Y$ lies in $\Omega$
because $i$ sees $Y$. At least one of these three points must be
in $Q$. Thus $B$ lies in $\Omega$ as well, since $y$ represents $x$
and cannot belong to $B$. But $B,\Sx,X\setminus\{x\}$ together
require $28+q+2$ places in $\Omega$.
\item If $v$ represents $x$, then all of $Y$ lies outside $\Omega$,
since $y$ represents $i$ and has no remaining neighbors there.
At least one of the three common neighbors in $Q$ represents a
member of $\Sx\setminus\{i\}$, which must see all of $Y$. This is
impossible.
\end{itemize}
The possible deficient point therefore misses just one core point.
Mark it if present. Distinct $28$-cliques in $G-P$ are disjoint.
The last two rules of Section 6 exclude overlaps of sizes one through
five. A larger overlap contains five full points, with a full point
on at least one side of the difference. Every uncovered vertex is
exceptional by the definition of regularity. The number of uncovered vertices is at most
$h-\sum_y f(y)\le3$, hence equals $j$. Thus $j\le h$, strictly
if there is a deficiency.

\topic{Case II. A witness maps $ab$ to some $vy$.}
Use $T,M_0,p$ defined above. All vertices outside $P\cup T$ are regular and full. The intersection rules with marks $T$ show that two distinct intersecting $28$-cliques have intersection size six or seven, with at least two marks and at most four unmarked points. Indeed, if an overlap contains five unmarked points, use a full point of the symmetric difference. If the symmetric difference consists only of marks, the union is a clique since $T$ is a clique. Choosing a $28$-subset and an outside full point in the union again contradicts the first rule.

Any clique of order $28$ containing a mark therefore contains at least two marks, by comparison with $M_0$. Any two meet because $|T|=3$, so their intersection contains at least two marks. In particular those with just two marks contain the same pair. We call all $28$-cliques meeting $T$ marked cliques. Every other $28$-clique is a block, since every vertex outside $P\cup T$ is regular. The marked cliques are disjoint from all blocks. Together with the blocks they cover $G-P$.

\newpage
\topic{Three marked cliques force a common seven-set.}
Suppose there are at least three marked cliques. We rule out the
following two possibilities in order. In both, $M,N,R_0$ are distinct
marked cliques with $|M\cap N|=6$.
\begin{enumerate}[leftmargin=19pt,itemsep=2pt,topsep=3pt]
\item A clique $M$ has exactly two marks. Take $N=M_0$ and any third
clique $R_0$. Both intersections with $M$ have the two marks and
exactly four full points.
\item All marked cliques contain $T$, but some $M,N$ meet in six
points. Take any third clique $R_0$. Now $M\cap R_0$ contains at
least three full points.
\end{enumerate}
Let $k=|M\cap T|$ be two or three, respectively. Place $k$ roles
of $V$ on the marks of $M$, which also belong to both $N$ and $R_0$.
Place $6-k$ roles of $U$ on full points of $M\cap R_0$. Put $z$
in $R_0\setminus(M\cup N)$, where at least $28-7-7=14$ points
are available. This puts all exterior roles of $S$ together in $R_0$.

Use the remaining $22$ points of $M$, all full, for $22$ roles
of $C$, and the $22$ points of $N\setminus M$ for $D$. The remaining
role of $C$ goes to $p$. The ten old roles in the core are distributed as follows
\[
\begin{array}{c|ccccc}
 k & C & U & V & X & Y\\ \hline
 2 & 1 & 1 & 2 & 3 & 3\\
 3 & 1 & 2 & 1 & 3 & 3
\end{array}
\]
Place $Z$ there as well. A missing partner of $p$ can host a role
of $X$, with other missing pairs handled as in Section 6. Use two
spare blocks for $A\setminus X$ and $B\setminus Y$. The exterior
roles of $C\cup U$ lie in $M$ and are full, and those of $D\cup V$
lie in $N$. Any mark used is in $D$ or $V$, neither of which
requires adjacency to the role of $C$ at $p$. This realizes $F$ in
both cases, a contradiction.

Every pair now shares $T$ and four full points. If the full four-sets
of $M\cap N$ and $M\cap R_0$ differ, their common part has size at
most three. Hence one of the four full points of $N\cap R_0$ lies
outside $M$. It sees the union of the two four-sets, contradicting
the five-neighbor rule. Thus every pair has the same intersection.

\topic{Offsets.}
One marked clique gives $j=0$. Two meeting in six give $j=50\bmod
28=22$. Otherwise $\ell\ge2$ marked cliques have union of size
$7+21\ell$, giving $j\in\{0,7,14,21\}$. This completes Case II.
Together with Case I and the trivial case $a(Q)\ge4$, we have
\[
 \boxed{a(Q)\ge d_j\quad\text{for every block }Q.}
\]
Consequently \eqref{bound} gives $e(G)\ge(\lambda+d_j/28)n-O_K(1)$.

\newpage
\section{Offsets zero through three}
Take $J_m$ with core $P$, $m\ge4$. Add $j\le3$ vertices complete
to $P$ and to one another. Write $u_i$ for the number of neighbors
of a given added vertex $y$ in block $i$. We claim that the graph
avoids $F$ exactly when, for each such $y$,
\begin{equation}\label{profiles}
 u_i\le4\ \text{for all }i,\qquad
 \text{no distinct }i,l\text{ have }u_i\ge3,\ u_l\ge2 .
\end{equation}
If $u_i\ge5$, map $Z,X,Y,V$ into $P$, put $C\cup U$ in block $i$
using five neighbors for $U$, and send $z$ to $y$. Use spare
blocks for $A\setminus X,B\setminus Y,D$. For the other violation
put $Z,S\setminus\{z\},a$ in $P$ and again use $y$ for $z$.
Put $B$ in block $i$ and $A\setminus\{a\}$ in block $l$, choosing
neighbors for $Y$ and $X\setminus\{a\}$. Two other blocks take $C,D$.
These witnesses need only a spanning copy of $F[\Sx]$ in $P$.
Keep its $Z$-positions and give the remaining ten roles the other
positions, which form a clique complete to the images of $Z$.

Conversely, assume \eqref{profiles} and suppose $F$ embeds.
Each displaced $Z$-role requires at least $99$ exterior neighbors,
whereas a block vertex has at most $27+3$. So at most three $Z$-roles
leave $P$, all at added vertices. At least $28-13-3=12$ points
of $A$ lie in one block. Every $Z$-role sees all of $A$, ruling out
displacement by \eqref{profiles}. Now a clique of old roles through
an added vertex has at most $10+3+4=17$ points. The four large
cliques therefore avoid the added vertices. By Section 2 some added
vertex must be used, necessarily for $z$.

Enlarge the preimage in $H$ of $P$ to ten vertices, avoiding $z$.
Every component left after deleting these ten and $z$ must fit in
one block. If $h$ points of $S$ survive the ten deletions then $h$
vertices outside $S$ were removed. For $h>1$, the other $h-1$ points
of $S$ occupy one block and see $z$, so $h\le5$. At least one of
$X,Y$ survives. If both do, the survivors of $A,B,S\setminus\{z\}$
form a connected set of size at least $55$. With just one side
surviving, at most seven deletions were on that side and
$S\setminus\{z\}$ together, leaving at least $28+9-7=30$ connected
points. Neither fits. For $h=1$, the one deletion outside $S$ must
remove $a$ or $b$ to break the bridge. The two surviving cliques
then occupy distinct blocks and force three and two contacts at
$z$, again violating \eqref{profiles}.

\topic{Extremizers.}
If a coordinate is at least three, maximality forces the profile
$(4,1,\ldots,1)$ up to permutation. Otherwise it forces the constant
profile $2$. These cost $m+3$ and $2m$, respectively. Use the cheaper
first profile for every added vertex. This gives saturation by the
two insertion witnesses and $J_m$, and proves \eqref{cheap} for
extremizers at these offsets.

An extremizer must have a block of boundary $j$ for large $m$. Otherwise Section 7
and \eqref{bound} give slope at least $\lambda+(j+1)/28$, contradicting
this construction. Case II of Section 7 would require $j=3$ but
excludes that offset. Case I gives no deficiency and exactly $j$
uncovered vertices. Every covered point is regular since its entire
clique sees $P$. Thus there are $m$ blocks with no edges between them.
The first two witnesses force \eqref{profiles} for the uncovered
vertices. Completing $P$ and the uncovered set separately and extending
each profile to a maximal one preserves avoidance by the converse.
Saturation therefore forces all these properties already. Counting
gives $c_{K,j}=\binom{q+j}{2}+3j$, as claimed.

\newpage
\section{Overlapping cliques for the other offsets}
Take a $q$-clique $P$ with a distinguished point $p$, and $m'\ge4$ disjoint blocks $Q_i$ of order $28$, each with a distinguished point $v_i$. Take also a graph $W$ that is the union of several $28$-cliques, called wings. The common part contains a set $T$ of size $d=3$ or $4$. Join $P$ to all outside points except for the edges from $p$ to $T$. Between $W$ and each $Q_i$, add just the edges from $T$ to $v_i$. There are no edges between different $Q_i$. The edges within $W$ are exactly those prescribed by the following unions.
\begin{itemize}
\item For $d=3$ use either two wings meeting in six vertices, or $\ell=2,3,4$ wings sharing seven vertices with disjoint remaining parts. The sizes of $W$ are $50,49,70,91$, giving offsets $22,21,14,7$.
\item For $d=4$ start with seven common vertices, including $T$. Take $\alpha$ wings with $21$ private vertices each, and $\beta$ further wings sharing one additional vertex and having $20$ private vertices each. Then $|W|=8+21\alpha+20\beta$. With $0\le\alpha\le3$ and $2\le\beta\le8$ these are all $28$ residues, since reduction modulo four determines $\alpha$ and then modulo seven determines $\beta$. Use this family only when $d_j=4$.
\end{itemize}
\begin{center}
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\tikzset{bx/.style={rounded corners=3pt,draw=ink,fill=ink!4,minimum height=.8cm,minimum width=2.6cm},ln/.style={line width=1.6pt,sea}}
\node[bx] (q) at (0,1) {$Q_i\setminus\{v_i\}$};
\node[bx,minimum width=1.1cm] (v) at (2.45,1) {$v_i$};
\node[bx,fill=warm!9,draw=warm,minimum width=1.3cm] (t) at (4.6,1) {$T$};
\node[bx,align=center] (u) at (7.6,1) {other common\\points};
\node[bx,align=center] (w) at (6.1,-.85) {remaining wing vertices};
\draw[ln] (q)--(v) (v)--(t) (t)--(u) (u)--(w) (t)--(w);
\node[below,text=ink,align=center] at (1,.05){Repeat the block\\and its marked vertex.};
\end{tikzpicture}

{\small\color{ink}Outside $P$. Thick segments denote complete joins. The graph inside the last box depends on the wings.}
\end{center}
\topic{Saturating outside $W$.}
We prove avoidance in Section 10. Every missing edge not internal to
$W$ creates $F$ on insertion. In all four placements below, use two
spare blocks for $C,D$.
\begin{itemize}
\item Between distinct blocks, place $A,B$ on these blocks with $ab$
the new edge and $\Sx$ on $P$, as in $J_m$.
\item From a block to $W\setminus T$, use that block and a wing
containing the new endpoint for $A,B$, respectively. Use the new
edge for $ab$, choose all of $Y$ outside $T$, and put $\Sx$ on $P$
with $p$ occupied by a role of $S$.
\item For the insertion of $py$, $y\in T$, use a block and a wing
as above, again keeping a role of $S$ at $p$. Place $a$ at $v_i$ and $b$ at $y$. Take the other two
points of $Y$ outside $T$. The old edge $v_i y$ realizes $ab$,
and the new edge allows $b$ to see all of $\Sx$.
\item For $xy$ with $x\in Q_i\setminus\{v_i\}$ and $y\in T$,
place $z$ at $v_i$, the rest of $\Sx$ on $P\setminus\{p\}$, and
$A$ on $(Q_i\setminus\{v_i\})\cup\{p\}$ with $p$ outside $X$.
Place $B$ in a wing with $Y\subseteq T$. Use $xy$ for $ab$.
Now $z$ sees all of $X\cup Y$, and no role in $T$ needs the edge
to $p$.
\end{itemize}

\newpage
\section{Why the wing constructions avoid the forbidden graph}
We test the graph of Section 9 \emph{before} adding any further edges.
The common points of $W$ and the additional shared point, if present,
are called nonprivate. There are at most eight. Every clique in $W$
lies in one wing. Distinct private parts have no edges between them,
and the extra shared vertex sees no private point of a wing lacking
it. A point of $W$ outside a given wing sees at most four points of
that wing outside $T$. Indeed it sees only nonprivate points there,
and the maximum is $7-3$ or $8-4$.

\topic{No displacement of $Z$.}
Suppose $F$ embeds. A vertex of $Z$ placed outside $P$ requires at
least $109+t-q=99$ neighbors outside $P$. Private points have only
$27$ and block points at most $27+d$. Thus any displaced $Z$-roles
use nonprivate points, and there are at most eight. At most $10+8$
old roles can then be in $P$.

Suppose there is a displaced role. Each of the four large cliques has
at least $26-18=8$ points outside $P$. Its exterior portion cannot meet
both a block and $W$, since such a clique has size at most $1+d\le5$.
It cannot lie in a block either. The displaced role must see all but
at most one of the exterior points in each large clique, hence at least
seven, but it sees at most one point per block. Each exterior portion
therefore lies in a wing. The nonprivate points, at most four private
parts, and possibly $z$ account for at most $8+4\cdot22+1=97$
exterior images. At least $111+t-q=101$ are required. Thus $Z$ maps
into $P$.

\topic{Location of the four large cliques.}
Use a prime for roles mapped outside $P$. There are at most ten old
roles in $P$, so each of $A',B',(C^*)',(D^*)'$ lies in a single
block or a single wing. No two fit in one block or wing since
$26+28-10>28$. At most two portions lie in $W$. In the six-point
case there are only two wings. Otherwise three wings have union of
size at most $7+3\cdot21=70$, while three portions need at least
$28+28+26-10=72$ places. Any two wings have union of size at most $50$.

\topic{No point of $U'$ or $V'$ lies in a block.}
If two points of $U$ are in a block, $X,Y,V$ must all be in $P$.
Their large cliques use other locations and no point outside the
block and $P$ sees two of its points. These ten roles exhaust the
old core positions. Thus $C^*$ fills the block and $z$ cannot see
$U$. Two points of $V$ in a block would force $X,Y,U$ into $P$,
already eleven roles.

If just one point of $U$ lies in a block, the other four are in $P$.
At least five of the eleven roles $X,Y,V,z$ are exterior. For a
single point of $V$ in a block, the other three are in $P$ and at
least five of the twelve roles $X,Y,U,z$ are exterior. In either case
at least four exterior roles other than $z$ must be in $T$ and the
single point must occupy $v_i$. If $z$ is in $P$, at least five
roles must be in $T$. Otherwise $z$ must see both $v_i$ and those
four marks. It cannot be another vertex of $Q_i$, so it too must
be in $T$. Both alternatives exceed $|T|\le4$.

\newpage
\topic{Case I. At least one of $U',V'$ is nonempty.}
At least one of $(C^*)',(D^*)'$ is now in $W$. We claim that
$A',B'$ are both in blocks. Otherwise by symmetry take $A'$ in $W$.
Then $B'$ lies in a block. If $(C^*)'$ is the other portion in $W$,
the two together cost at least $56-50=6$ core positions, and $V$
costs another four. If $(D^*)'$ is the other portion there, the
corresponding costs are $54-50=4$ and five for $U$. Either way
at least two points of $Y$ are in a block. Both must see the same
exterior point of $U$ or $V$ in $W$, which is impossible.

Thus $A',B'$ occupy distinct blocks. Each of $X',Y'$ has size at
most one, because it must see a point of $W$. If at least one
survives, it occupies its block's $v_i$, with $U'\cup V'$ in $T$.
If $z$ is exterior, it too must lie in $T$. It must see $v_i$ and
a member of $U'\cup V'$, and no second point of $Q_i$ sees $T$.
At least four of $X,Y$ are in $P$, so at least four of $S$ are
exterior. As $S'\subseteq T$, equality holds, and $P$ is filled by
$Z$, four roles from $X\cup Y$ and six from $S$. Every one of
these core roles must see all of $S'$. This contradicts the missing
edges from $p$ to $T$.

If $X'=Y'=\varnothing$, only four old core positions remain.
Thus $U'$ is nonempty. If $V'$ is also nonempty, the exterior parts
of $C^*,D^*$ together need at least $54-4=50$ places in $W$.
Equality requires two wings meeting in six, which exhaust $W$.
All four remaining core positions are spent. Now $z$ in a block
would need to see at least five exterior points of $U,V$ in $W$,
but a block point sees at most four there. If $V'$ is empty then
$X,Y,V$ fill the old core positions and $C^*$ fills a wing.
Its five $U$-roles all avoid $T$ because they see the entire core.
No point outside this wing and $P$ sees all five, leaving no place
for $z$.

\topic{Case II. Both $U'$ and $V'$ are empty.}
Nine old core positions are used. The two exterior parts of $A,B$
need at least $55>50$ points, so one, say $B'$, lies in a block.
If $z$ lies in $P$, both cliques are intact. The edge $ab$ must
use a block-to-$T$ edge, and its endpoint in $T$ must see the
entire core, an impossibility.

Otherwise at least two points of $Y$ remain outside $P$. Seeing both
forces $z$ into the block of $B'$. Hence $B$ uses the last core
position and $B'$ together with $z$ fills the block. The intact
$A$ is in a wing since $X$ sees $z$ and distinct blocks have no
edges between them. Thus $z$ occupies $v_i$ and $X$ lies in $T$.
The role $b$ must be in $P$, since the only point of $Q_i$ seeing
$a$ is already used by $z$. Every role in $P$, namely $Z,U,V,b$,
must see $a$, a contradiction.

\topic{Completion.}
Add edges greedily inside $W$ while avoiding $F$. This gives
saturation by Section 9 and costs only $O(1)$ extra edges. Choose
a fixed $W$ with offset $j$ and take $m'=m-\lfloor|W|/28\rfloor$
blocks. Each contributes $28q+378+d_j$ edges, giving the upper
bound $(\lambda+d_j/28)n+O_K(1)$ for the remaining offsets.

\newpage
\section{Proof of the recurrence}

Fix $j$ and take an extremizer of order $q+28m+j$. Sections 8--10 justify \eqref{cheap}, so \eqref{bound} and Section 7 apply. The upper bound is $(\lambda+d_j/28)n+O_K(1)$. Subtract $(L+2d_j/28)|O|$ from the right side of \eqref{bound}. The result is
\[
 (1-2d_j/28)|D_1|+
 \sum_{Q\in\mathcal B}\Big(a(Q)(1+\mathbf1_{\{a(Q)<27\}})-2d_j\Big).
\]
All terms are nonnegative by the boundary bound. The sum is $O_K(1)$ by the upper bound on $2e(G)$ and $n-|O|=O_K(1)$. Each block of boundary greater than $d_j$ costs at least one unit. Thus all but boundedly many vertices outside $P$ belong to blocks with boundary exactly $d_j$. Such blocks have no outside neighbors other than the core and the bounded set of exceptions. There are boundedly many types up to permutations within a block, with all exceptions individually labeled. For $u$ exceptions there are at most $2^{28u}$ possible labeled contact matrices.

For large $m$ some type occurs more than $|V(F)|+2$ times. One may remove a copy or add a new identical copy while preserving saturation. Indeed, in any proposed forbidden embedding in the enlarged graph, all vertices using the new block may be moved together to an unused old copy. For a missing edge from the new block, choose an identical old block avoiding the other endpoint. Take a witness for the corresponding old nonedge. Swapping the two blocks is an automorphism before insertion and fixes that endpoint, so it transports the witness to the desired one. All old nonedges retain their witnesses. On deletion, if a witness for a remaining nonedge used vertices in the deleted block, move only those vertices into an identical block avoided by the entire witness. Such a block exists since a witness meets at most $|V(F)|$ blocks, and neither endpoint is in the deleted one.

The change in edge count has magnitude $28q+378+d_j$. Adding at $m$ gives the upper bound on the difference, and deleting at $m+1$ gives the lower bound. Hence
\[
 \sat(q+28(m+1)+j,F)-\sat(q+28m+j,F)=28q+378+d_j .
\]
This gives \eqref{main} by iteration. Dividing by $n$ on the finitely many progressions gives exactly the
claimed limits. For a positive integer $b$ with $28\nmid b$, the progression $q+mb$ visits both
offset zero and some nonzero offset infinitely often, and their
limits are different. This proves the minimality of $28$ and completes
the proof.\hfill$\square$

\begingroup\small
\renewcommand{\refname}{References}

\endgroup

\begin{thebibliography}{5}
\setlength\itemsep{2pt}

\bibitem{CP} A. Cameron and G. J. Puleo. A lower bound on the saturation number, and graphs for which it is sharp. Discrete Math. 345 (2022), 112867. \href{https://arxiv.org/abs/2004.05410}{arXiv:2004.05410}.
\bibitem{LPZ} M. Lu, Y. Pan and H. Zhang. A counterexample to Tuza's saturation conjecture. \href{https://arxiv.org/abs/2612.41430v1}{arXiv:2612.41430v1}, 24 December 2026.
\bibitem{Jung} H. C. Jung. Every Connectivity, a Sharper Ceiling, and the Exact Limit 659/28 for Counterexamples to Tuza's Saturation Conjecture. \href{https://www.transoperability.com/research/1364/}{Public record 1364}, v1.0.0, 25 December 2026. \href{https://doi.org/10.5281/zenodo.25627956}{doi:10.5281/zenodo.25627956}.
\bibitem{Pal} D. P\'alv\"olgyi (contributor). Graph saturation numbers with no period of convergence. \href{https://hexagonmath.org/2612.09077v2}{Hexagon 2612.09077v2}, 27 December 2026.

\bibitem{Tuza} Z. Tuza. A generalization of saturated graphs for finite languages. In Proc. 4th International Meeting of Young Computer Scientists, MTA SZTAKI Tanulm\'anyok 185, Budapest, 1986, 287--293.
\end{thebibliography}
\end{document}